\documentclass[12pt,oneside]{article}
\usepackage[a5paper,hmargin=21mm,top=21mm,bottom=24mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Symbolic powers in high projective embeddings}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\NN}{\mathbb N}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cT}{\mathcal T}
\newcommand{\cA}{\mathcal A}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\fr}{\mathfrak}
\newcommand{\bo}{\boxtimes}

\DeclareMathOperator{\im}{im}

\title{Symbolic powers in high projective embeddings}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a positive integer $s$. For a smooth geometrically integral projective variety of positive dimension embedded by a sufficiently high complete power of an ample line bundle, the symbolic and ordinary $s$th powers of the defining ideal differ exactly in degrees $s+1$ through $2s-1$. The $s$th power of the ideal sheaf has no higher cohomology in twists at least $2s-1$. Both bounds are sharp in positive dimension for every fixed exponent at least two. The results hold over arbitrary fields. The proof identifies the successive quotients of a filtration by products of pair diagonal ideals with spaces of conormal forms. One spare factor suffices for surjectivity and two suffice for injectivity. We deduce exact saturation numbers and a containment criterion for two fixed exponents.
\end{abstract}
\clearpage\tableofcontents
\section{Two thresholds}\label{intro}
A quartic which vanishes twice along a projective variety need not come with a factorization. Even expressing it as a \emph{sum} of products of quadrics is a condition on its coefficients. Vanishing twice can be checked in local coordinates near the variety. The expression by products requires solving a single linear system in the ambient polynomial ring. The question is when these two tests give identical answers.

For instance take the rational normal quartic. The determinant
\[
 \begin{vmatrix}
 x_0&x_1&x_2\\
 x_1&x_2&x_3\\
 x_2&x_3&x_4
 \end{vmatrix}
\]
vanishes twice on the curve. It cannot be a sum of products of two equations of the curve, since each equation has degree at least two. Multiplication by $x_0$ changes the answer. Elimination with the top left pivot gives the identity
\begin{align*}
 x_0\det &= (x_0x_2-x_1^2)(x_0x_4-x_2^2)\\
 &\qquad -(x_0x_3-x_1x_2)^2.
\end{align*}
Here every parenthesis is an equation. Which features of this calculation persist for varieties without any preferred matrix presentation?

We answer this question after allowing the embedding to become sufficiently positive. The example predicts three distinct phenomena. The first nonzero equation of multiplicity two has degree three. Every equation of multiplicity two and degree four is a sum of products. Finally every higher degree is covered by multiplying such products by polynomials. The last assertion requires uniform control when the ambient dimension grows.

\subsection{Notation and conventions}
Let $k$ be a field, $X$ a nonempty smooth projective $k$-scheme of dimension $r$, and $L$ an ample line bundle. Throughout, put
\[
 B=L^m,\quad V=H^0(X,B),\quad S=\Sym_k V .
\]
Write $\PP=\PP(V^*)$ for the space of lines in $V^*$, so $S$ is its polynomial ring. We only consider $m$ large enough that $B$ is very ample. Use the complete embedding, with ideal $I\subset S$ and ideal sheaf $\II$. In particular $I_1=0$. All these symbols, even $\PP$, can depend on $m$.

Let $\fr m=S_+$ and let
\[
 J_s=(I^s:\fr m^\infty)
\]
be the saturation. In nonnegative degrees this means
\[
 (J_s)_d=H^0(\PP,\II^s(d))\subset S_d .
\]
If $X$ is integral, set $I^{(s)}=I^s S_I\cap S$. We will recall why $J_s=I^{(s)}$ in this case. The saturation formulation permits passage to arbitrary extension fields, even when geometric integrality has not been assumed.

For a subspace $U\subset S_e$ we write $U^j$ for the span of products of $j$ elements. For a bundle $E$ on $X$ we write $E(d)=E\otimes B^d$. The conormal bundle will be denoted by $F=\II/\II^2$.

\begin{theorem}[Products and interpolation]\label{main}
Fix $s\ge1$. There is an integer $m_0(X,L,s)$ such that, for every $m\ge m_0$, the following hold simultaneously.
\begin{enumerate}
\item In every degree $d\ge 2s$,
\[
 (J_s)_d=(I^s)_d= I_2^s S_{d-2s}.
\]
\item For every $d\ge2s-1$ and $i>0$,
\[
 H^i(\PP,\II^s(d))=0.
\]
\item If $s\ge2$, $X$ is geometrically integral and $r>0$, then
\[
 H^1(\PP,\II^s(2s-2))\ne0 .
\]
\item Put $j=s-1$. For $d\ge 2j+1$,
\[
 I_2^j\otimes S_{d-2j}
 \longrightarrow H^0(X,(\Sym^j F)(d))
\]
is onto, and the bundle on the right has zero higher cohomology. For $d\ge 2j+2$ the kernel of the induced map from $I_2^j S_{d-2j}$ is
\[
 I_2^{j+1}S_{d-2j-2}.
\]
\end{enumerate}
\end{theorem}

The exponent stays fixed while the twisting degree runs through an infinite interval. No assertion that one embedding works for all exponents is implicit. We make no assumption on the characteristic, including in the interpolation assertion for an infinitesimal neighborhood of order exceeding the characteristic.

\begin{theorem}[Exact defect]\label{exact}
Suppose $X$ is geometrically integral and $r>0$. For fixed $s\ge2$ and all sufficiently large $m$,
\[
 (I^{(s)})_d\ne (I^s)_d
 \quad\Longleftrightarrow\quad
 s+1\le d\le2s-1 .
\]
The least $a\ge0$ for which
\[
 (I^s:\fr m^a)= I^{(s)}
\]
is $s-1$. For fixed positive $t$ as well, and after increasing $m$ if necessary,
\[
 I^{(s)}\subseteq I^t
 \quad\Longleftrightarrow\quad s\ge2t-1 .
\]
This containment criterion also holds for $s=1$.
\end{theorem}

The equality in the first theorem gives more than a bound on the largest degree of the defect. It computes the image of the multiplication map in the first possible degree of the ordinary power. The second theorem then shows that decreasing the uniform degree bound by one fails for every variety in its scope.

\subsection{Why the degrees differ by one}
There are two problems about a prescribed normal Taylor coefficient of order $j$. First, can one produce it by a polynomial? Second, can one describe all relations among polynomial representatives? For $j=1$, in local parameters the equation of a pair gives the expression
\[
 t_a t_b-t_{a+b}t_0 .
\]
Think of $t_a$ as one occurrence of a monomial with exponent vector $a$. To construct a prescribed coefficient, merge along a path of unit steps to the desired index. A third occurrence holds whichever exponent remains. To compare two paths use associativity of merging three entries. This comparison may itself require an additional entry to hold the remainder.

For $j$ normal factors one has $j$ disjoint pairs. The same remainder can serve all of them. This leads to $2j+1$ for construction and $2j+2$ for relations. We will prove these statements in a completed local calculation and transfer them to the projective embedding. In particular the use of symmetric powers throughout has to be justified in characteristics dividing $j!$.

\subsection{How to read the proof}
Sections \ref{background} and \ref{prelim} separate the geometric questions involved. Sections \ref{rows} and \ref{normal} carry out the algebra of the local model. Sections \ref{carrier}--\ref{comparison} construct and compare sheaves on an auxiliary projective space. The embedding used there stays fixed as $m$ grows. Section \ref{sections} takes global sections and proves the assertions in individual degrees. Section \ref{uniform} passes to the full degree range. Section \ref{low} proves sharpness of the saturation bound. Section \ref{obstruction} proves sharpness for interpolation by exchanging two points. The final sections compute numerical consequences and examples.
 
\section{Relation to earlier results}\label{background}
\subsection{Powers of ideal sheaves}
The square case of the second assertion has a direct predecessor. Wahl \cite{Wahl} studied the vanishing
\[
 H^1(\PP,\II^2(d))=0,\qquad d\ge3,
\]
and proved it for sufficiently high embeddings, as well as for Veronese embeddings in his setting. His work relates this question to Gaussian maps and deformations of cones. His high embedding result supplies the $s=2$ interpolation precedent. The problem for a canonical curve is quite different from the high embedding problem. Passing to a power of the canonical bundle changes that particular embedding. We draw no conclusion about the canonical model from this operation.

The integer $2s-1$ also occurs in the work of Bertram \cite{Ber} and Vermeire on curves. Vermeire \cite[Theorems 1.2 and 1.3]{Vermeire} recounts Bertram's bound and proves vanishing in positive cohomological indices in this twist range for smooth curves of embedding degree at least $2g+3$ under the hypotheses there. In particular the bound in the twisting degree is already present for curves, with much stronger uniformity in the exponent in that setting. Theorem \ref{main} gives the corresponding range in arbitrary dimension for each fixed exponent and also controls the polynomial ideal.

For comparison, Ein, H\`a and Lazarsfeld \cite[Theorem A and Corollary B]{EHL} bound the saturation degree for smooth complex varieties using the generator degrees. For an ideal generated by quadrics in the ambient space $\mathbb P^r$, their estimate gives at most $2s+r$ for the $s$th power, with zeros used for missing generator degrees. This applies to all exponents on a fixed embedding. Here $r$ grows with the embedding. Removing that term for each fixed $s$ requires controlling multiplication as the spaces of sections grow.

One source of vanishing theorems for ideal powers is the blowup along the variety. Bertram, Ein and Lazarsfeld \cite{BEL} give results in terms of degrees of defining equations and codimension. As one increases $m$, even the codimension of a curve tends to infinity. A numerical estimate which pays a positive amount for each of the defining equations in a regular sequence can therefore lose the fixed-degree information sought here. Our products will be on a fixed number of copies of $X$. The ambient dimension enters only when applying the cohomology of projective space.

For comparison, results on asymptotic regularity such as those of Cutkosky, Herzog and Trung \cite{CHT}, Kodiyalam \cite{Kod}, and Cutkosky, Ein and Lazarsfeld \cite{CEL} study increasing powers of a fixed ideal or ideal sheaf. Holding the exponent fixed and changing the ambient polynomial ring reverses the roles of the parameters. A threshold for eventual linear behavior with the embedding held fixed need not provide a single degree to which regularity can first be applied for all large embeddings.

\subsection{Saturation and multiplication}
There are two adjacent obstructions in the comparison of polynomial equations with infinitesimal data. Write $sX$ for the closed subscheme defined by $\II^s$. In degree $d\ge0$ the sequence is
\begin{align*}
0 &\longrightarrow (J_s/I^s)_d
 \longrightarrow (S/I^s)_d\\
 &\longrightarrow H^0(sX,\OO_{sX}(d))\\
 &\longrightarrow H^1(\PP,\II^s(d))
 \longrightarrow0 .
\end{align*}
Thus normal interpolation computes the cokernel, and saturation computes the kernel. In degree $2s-1$ we will see a zero cokernel and a nonzero kernel under the hypotheses of Theorem \ref{exact}. Even an optimal interpolation result in this example would leave a genuine question about products.

This distinction is related to the difference between regularity of an ideal and of its sheaf. Ideals with linear powers give especially strong control. For example Bruns, Conca and Varbaro \cite{BCV} study maximal minors and include the Veronese surface in their discussion of linear powers. Linear resolutions of the powers of an ideal generated by quadrics imply saturation from degree $2s$ by the local cohomology description of regularity. We need no assumption of linear resolutions. In fact a variety with nonzero top structure sheaf cohomology may already prevent a linear resolution of its own ideal in every sufficiently large complete embedding.

To see the last point for $r\ge1$, take $\dim\PP>r+1$ and $H^r(X,\OO_X)\ne0$. The ideal sequence gives
\[
 H^{r+1}(\PP,\II)\cong H^r(X,\OO_X)\ne0.
\]
If $\II$ were $2$-regular, propagation of regularity would kill the group on the left since $0\ge 2-(r+1)$. Thus a proof requiring a linear resolution at exponent one would exclude, for instance, curves of positive genus.

\subsection{Symbolic powers and secants}
Differential tests for symbolic powers in polynomial rings go back to Zariski and Nagata. We use instead a local complete intersection argument on the punctured cone. Ordinary iterated derivatives can miss a pure $p$th power in characteristic $p$. The operation we need keeps coefficients of a formal expansion, with no factorial factors. The distinction is also familiar in the study of prolongations and secant varieties, for which see Sidman and Sullivant \cite{SS}.

Rank conditions on secant varieties supply a useful source of forms. An $(s+1)$-rowed minor of a matrix of linear forms which has rank one along $X$ vanishes there to order at least $s$. Such equations arise naturally from multiplication maps of line bundles, as in the study of determinantal presentations by Eisenbud, Koh and Stillman \cite{EKS}. We will construct a minor with a specialization of determinant $\pm1$ in every characteristic. No description of the ideal of a secant variety is needed.

For a prime ideal in a regular ring the uniform containment theorems of Ein, Lazarsfeld and Smith \cite{ELS} and Hochster and Huneke \cite{HH} give containment results in terms of height or related invariants. Here the height can grow with $m$. Our fixed-pair criterion uses a different source of uniformity. After the initial degree of the symbolic power passes the saturation threshold of the target ordinary power, containment follows. A single explicit minor proves the converse.

The saturation number studied by Herzog, Karimi and Mafi \cite{HKM} is another way of measuring this difference between ideal powers. We use only the definition by colon ideals and give the short proof in our setting below. We will also distinguish it from the degree where saturation first agrees permanently with the original ideal. Even for these embeddings the answers $s-1$ and $2s$ have different meanings.

\subsection{Diagonals and high embeddings}
The use of auxiliary products for syzygies is classical. Green's Koszul cohomology \cite{Green} and the study of high embeddings by Ein and Lazarsfeld \cite{EL} are part of the background. In particular, generation of the ideal by quadrics for high embeddings is familiar. We obtain it here as the exponent-one case so that the same proof covers all characteristics.

Restriction to a diagonal represents multiplication of sections. The additional issue for powers is disjointness. Products of equations occur on disjoint pairs of factors. An intersection condition imposed independently at many pair diagonals gives a different construction. Our source is a \emph{sum of products} over matchings, followed by coinvariants. We compare a layer of this sum with a product of squared diagonals sharing a common point. The common point is distinguished, so those diagonals are independent in their other coordinates.

These comparisons identify the precise questions addressed here. Does a fixed power admit a saturation bound independent of the embedding dimension as positivity increases? Is the bound the initial degree of that ordinary power? Does the curve interpolation range survive in higher dimension in this fixed-exponent limit? We give affirmative answers in the stated setting. We do not ascribe these formulations to the authors above or claim a general priority statement about every special case.

\section{From homogeneous ideals to normal coefficients}\label{prelim}
\subsection{The role of the cone}
For a homogeneous ideal $H$ and a homogeneous polynomial $f$, membership in the saturation of $H$ can be checked on the standard affine charts. Indeed for each variable $x_i$ there must be a power $x_i^{a_i}$ carrying $f$ into $H$. Choosing all $a_i\ge1$, any monomial of degree $1+\sum_i(a_i-1)$ is divisible by one of these powers. This proves the converse to the evident localization implication. The same criterion proves the interpretation by global sections of the ideal sheaf in degree $d\ge0$.

\begin{lem}\label{symbolic}
If $X$ is integral then $J_s=I^{(s)}$ for all $s\ge1$.
\end{lem}
\begin{proof}
Off the origin, the affine cone over $X$ is the complement of the zero section in the tautological line bundle. This is seen on $x_i\ne0$ by adjoining the invertible variable $x_i$ to the degree-zero coordinate ring of the corresponding chart. In particular this punctured cone is smooth and integral, regularly embedded in the punctured affine space.

Let $\cJ$ be its ideal on this open ambient space. For each $j$ the natural multiplication map
\[
 \Sym^j(\cJ/\cJ^2)\longrightarrow
 \cJ^j/\cJ^{j+1}
\]
is an isomorphism by regularity of the immersion. Thus the right side is locally free on an integral scheme. A section zero at the generic point is zero. Beginning with $\OO/\cJ$, apply this successively to the image of a polynomial belonging generically to $\cJ^s$. Its image in $\OO/\cJ^s$ vanishes everywhere on the punctured space. This is exactly the saturation condition. Conversely saturation implies membership at the generic point since some coordinate is invertible there.
\end{proof}

The same proof works component by component if $X$ is smooth with several components. We will not use a convention about symbolic powers of a nonprime ideal. Instead every base extension will be made with the saturated power. Flat field extension commutes with homogeneous pieces of $I$ by their definition as kernels, with products by exactness, and with $J_s$ by cohomology and flat base change. In particular a nonzero defect detected over an algebraic closure descends as a nonzero vector space, whether or not the chosen polynomial descends.

\subsection{The normal bundle convention}
Let $P^1(B)$ denote the sheaf of first principal parts. We use the two projections $p_1,p_2$ on $X\times X$ and the ideal $D$ of the diagonal. Our convention is
\[
 P^1(B)=p_{2*}\big(p_1^*B\otimes\OO/D^2\big).
\]
Its fiber at $y$ consists of sections on the first infinitesimal neighborhood of $y$. Smoothness gives an exact sequence
\[
 0\to \Omega_X^1\otimes B\to P^1(B)\to B\to0 .
\]
Evaluation of sections gives a surjection
\[
 V\otimes\OO_X\to P^1(B)
\]
since the complete system separates tangent vectors and has no base points. To check the statement over arbitrary residue fields one may extend to an algebraic closure and check on closed points there.

\begin{lem}\label{firstjet}
With $U$ the kernel of this evaluation, there is a natural isomorphism $U\simeq F(1)$. Moreover
\[
 U=p_{2*}(p_1^*B\otimes D^2).
\]
\end{lem}
\begin{proof}
The second assertion is left exactness of direct image. For the first, compose evaluation of jets with evaluation of values. The kernel of the composite is $\Omega^1_{\PP}(1)|_X$ by the Euler sequence. The map from this kernel to $\Omega_X^1\otimes B$ sends a linear relation among the values to the corresponding combination of differentials in a local frame. The terms differentiating a change of frame cancel because the values satisfy that relation. This is precisely the cotangent map in the conormal sequence, twisted once. Its kernel is $F(1)$.
\end{proof}

For a quadratic equation $q=uv-wz$, choose a frame at $y$. The first normal coefficient, interpreted by the lemma and evaluated at a separate point $x$ in the linear slot, is
\begin{align*}
 &u(x)v(y)+v(x)u(y)\\
 &\quad -w(x)z(y)-z(x)w(y).
\end{align*}
The function vanishes to second order at $x=y$. The constant term is $2q(y)$ and the first derivative is the derivative of $q$ on $X$. The same formula applies by linearity to any quadratic relation with any number of summands. For the square of a normal equation we take the product of these expressions in two separate variables and pass to their symmetric product. Polarizing with two labeled derivatives would introduce a different normalization.

\subsection{Successive normal forms}
For the projective embedding, regularity of the immersion gives
\begin{equation}\label{seq}
 0\to \II^{j+1}(d)\to \II^j(d)
 \to (\Sym^j F)(d)\to0 ,
\end{equation}
where $\II^0=\OO_{\PP}$ and the last term is pushed forward from $X$. In the degree ranges of interest, our aim is to compute the map on sections directly on products of equations. Define
\[
 C_{j,d}= I_2^j S_{d-2j}\quad (d\ge 2j).
\]
In particular $C_{0,d}=S_d$. Multiplication gives $C_{j+1,d}\subset C_{j,d}$ when both are defined.

It will be important to keep three spaces separate. The first is $C_{j,d}$, constructed only with quadratic equations. The second is $(I^j)_d$, in which equations of arbitrary degree may be used. The third is $(J_j)_d$, defined by order of vanishing. Before proving the theorem we only know the inclusions in this order. The comparison of the first with the third will take place one layer at a time, starting with $j=0$.

\begin{prop}\label{reduce}
Fix $s$ and $d\ge 2s-1$. Suppose for $0\le j<s$ the maps
\[
 C_{j,d}\to H^0(X,(\Sym^jF)(d))
\]
are onto and the targets have zero higher cohomology. Then $\II^s(d)$ has zero higher cohomology. If $d\ge2s$ and every displayed map has kernel $C_{j+1,d}$, then $(J_s)_d=C_{s,d}$.
\end{prop}
\begin{proof}
The higher cohomology of $\OO_{\PP}(d)$ vanishes. In \eqref{seq} surjectivity from the indicated subspace implies surjectivity from the entire middle space of sections. The long exact sequence therefore gives the higher vanishing by induction. For the second statement begin with equality of $C_{0,d}$ and the sections of $\OO_{\PP}(d)$. Taking kernels in \eqref{seq} propagates equality one step at a time.
\end{proof}

\section{Pair relations in a polynomial ring}\label{rows}
We now develop the local calculation independently of geometry. It has two ingredients. A symmetric monomial records exponents with multiplicity. A product of pair relations records how these exponents can be merged while disjoint pairs are held fixed.

\subsection{A multigraded polynomial ring}
Let $R$ be any commutative ring, and use a nonnegative integer $n$ for the number of local parameters. Take one variable $t_a$ for each $a\in\NN^n$, including zero. Give $t_a$ ordinary degree one and weight $a$. Write
\[
 T=R[t_a:a\in\NN^n],\qquad
 q(a,b)=t_a t_b-t_{a+b}t_0 .
\]
Let $Q$ be the ideal generated by all $q(a,b)$. For an ordinary degree $D$ and weight $\alpha$ write $T_{D,\alpha}$ for the corresponding summand, using similar notation for ideals and quotients. Each such summand has a finite monomial basis. All vector inequalities below are componentwise. The notation $|u|$ means the sum of the coordinates.

The map $t_a\mapsto z x^a$ to $R[z,x_1,\ldots,x_n]$ has kernel $Q$. Indeed every monomial of positive degree $D$ and weight $\alpha$ can be merged to
\[
 t_\alpha t_0^{D-1}.
\]
Its image is $z^Dx^\alpha$. Distinct pairs $(D,\alpha)$ give independent monomials and the constant term is unchanged. The proof also shows that the subspace of degree two in the kernel is spanned by differences of monomials with the same weight.

A product in $Q^h$ can be written as a sum of
\begin{equation}\label{product}
 q(a_1,b_1)\cdots q(a_h,b_h)\, W,
\end{equation}
where $W$ is a monomial of degree $D-2h$. Modulo $Q^{h+1}$ its class depends on $W$ only through degree and weight. Indeed the difference between two choices of $W$ is in $Q$. We use the term \emph{residual factors} for the occurrences in $W$.

\subsection{The normal coefficient map}
Introduce independent variables $Z_u$ for $|u|\ge2$. Set $Z_0=Z_{e_i}=0$ for every unit vector $e_i$. Define
\[
 t_a\longmapsto x^a+Z_a
\]
and assign weight $u$ to $Z_u$ and weight $e_i$ to $x_i$. The substitution forgets ordinary degree, but we use it only on individual homogeneous summands. The constant term in $Z$ of every pair relation vanishes. Its linear term is
\[
 x^a Z_b+x^b Z_a-Z_{a+b}.
\]
Consequently the coefficient of total $Z$-degree $h$ on a product in $Q^h$ depends only on its class modulo $Q^{h+1}$. Write
\[
 \lambda_h:(Q^h/Q^{h+1})_{D,\alpha}
 \longrightarrow N_{h,\alpha}
\]
for this map. The target is the free module with basis
\begin{equation}\label{basis}
 x^{\alpha-\sum_i u_i}Z_{u_1}\cdots Z_{u_h},
 \qquad
 |u_i|\ge2,\quad \sum_i u_i\le\alpha,
\end{equation}
indexed by multisets. For $h=0$ the target has basis $x^\alpha$.

\begin{theorem}[The residual factor calculation]\label{local}
The map $\lambda_h$ is onto if $D\ge2h+1$. It is an isomorphism if $D\ge2h+2$. For $h=0$ it is already an isomorphism at $D=1$.
\end{theorem}
The ring of coefficients may have torsion. In particular the theorem includes reduction of the same chosen representatives modulo every prime.

\subsection{Lifting a basis element}
First choose a path of unit steps
\[
 0=v_0,\ v_1,\ldots,v_p=u,\qquad
 v_i-v_{i-1}=e(i).
\]
For each step take the negative of $q(v_{i-1},e(i))$. Its linear image is
\[
 Z_{v_i}-x^{e(i)} Z_{v_{i-1}}.
\]
Multiplying this expression by $x^{u-v_i}$ and summing gives $Z_u$ by telescoping. No power of $x$ was inverted.

For the multiset $u_1,\ldots,u_h$ in \eqref{basis}, fix such a path for each occurrence, even if some indices agree. Choose one step on each path and denote the endpoints of the chosen steps by $w_1,\ldots,w_h$. Take the product of the associated negative relations and multiply by
\[
 t_{\alpha-\sum_i w_i}\,t_0^{D-2h-1}.
\]
The exponent vector in the first factor is nonnegative since $w_i\le u_i$. Sum over the step choices. In total $Z$-degree $h$, the residual monomial contributes just $x^{\alpha-\sum_i w_i}$. Splitting this as
\[
 x^{\alpha-\sum_i u_i}\prod_i x^{u_i-w_i}
\]
reduces the calculation to $h$ independent telescoping sums. Thus the image is exactly \eqref{basis}. For $h=0$ the merged monomial does the job. This proves the surjectivity assertion of Theorem \ref{local}.

In particular, when a multiset contains $p$ identical indices in characteristic $p$, the answer is still the single monomial $Z_u^p$ with the indicated residual weight. We never sum over permutations of the chosen paths.

\subsection{Associativity of merging}
Suppose now $D\ge2h+2$ and $h>0$. Fix $h-1$ of the pair relations in \eqref{product}. Subtract their total weight from $\alpha$ and denote the result by $\beta$. For $a+b\le\beta$ let $g(a,b)$ be the class of the product with the remaining pair equal to $q(a,b)$ and the residual weight equal to $\beta-a-b$. The residual factors may be chosen arbitrarily with that weight.

This function is symmetric, $g(a,0)=0$, and
\begin{align}
 g(a,b)+g(a+b,c)&=g(b,c)\notag\\
 &\quad +g(a,b+c)\label{cocycle}
\end{align}
whenever $a+b+c\le\beta$. For the last assertion use the polynomial identity
\begin{align*}
 &q(a,b)t_c+q(a+b,c)t_0\\
 &\qquad=q(b,c)t_a+q(a,b+c)t_0 .
\end{align*}
Both sides are $t_a t_b t_c-t_{a+b+c}t_0^2$. Multiply by the fixed relations and by a monomial with $D-2h-1$ occurrences of weight in total $\beta-a-b-c$. This last monomial is the reason for requiring a second residual factor. The four residual weights, when the displayed individual $t$'s are included, are exactly those defining \eqref{cocycle}.

\begin{lem}\label{primitive}
On the box $0\le u\le\beta$ there is a function $H$ with values in the layer under consideration, determined by
\[
 H(0)=0,\qquad H(a+e)=H(a)-g(a,e)
\]
for unit steps $e$. It satisfies
\[
 g(a,b)=H(a)+H(b)-H(a+b).
\]
\end{lem}
\begin{proof}
Two paths to the same vector differ by adjacent interchanges of steps. Inserting $a,e,f$ into \eqref{cocycle} shows that the increment for steps $e,f$ in that order is
\[
 -g(e,f)-g(a,e+f),
\]
which is symmetric in $e,f$. All intermediate indices lie in the box. This proves well-definedness, and $H(e)=0$ follows from normalization.

The desired identity holds for $b=0$. To pass from $b$ to $b+e$, solve \eqref{cocycle} for $g(a,b+e)$. Substituting the induction hypothesis and the recursion gives
\begin{align*}
 g(a,b+e)
 &=H(a)+H(b)-H(a+b)\\
 &\quad +H(a+b)-H(a+b+e)\\
 &\quad -H(b)+H(b+e),
\end{align*}
as required.
\end{proof}

\subsection{Finishing the layer calculation}
Choose once and for all a path to every index, for instance in increasing coordinate order. For the first pair in \eqref{product} apply Lemma \ref{primitive}. Each of the three $H$ terms is a signed sum of elementary steps on the chosen path to an index $u$ with $u\le a_1+b_1$. Every term leaves sufficient weight to treat the second pair by the same rule. The coefficients $+1,+1,-1$ and the three indices used for the second pair depend only on that pair. Continue in this manner.

For clarity, after the expansion a typical sum corresponding to a fixed choice of $u_i\in\{a_i,b_i,a_i+b_i\}$ contains every choice of one step from each of the chosen paths. The residual monomial always has weight $\alpha-\sum_i w_i$. All such choices are allowed, so the sum is precisely the representative constructed in the surjectivity proof, up to the product of the signs. Terms for zero or unit indices vanish. Permuting $u_i$ leaves the representative unchanged because the product is commutative and the paths were fixed by index.

These representatives therefore span the layer. They map to independent basis vectors, which proves injectivity and completes Theorem \ref{local}.

\begin{cor}\label{free}
If $D\ge2h$ and $h\ge1$, the component $(T/Q^h)_{D,\alpha}$ is free over $R$. Its rank equals the number of multisets in \eqref{basis} of sizes $0$ through $h-1$. Substitution followed by discarding terms of $Z$-degree at least $h$ is injective on that component.
\end{cor}
\begin{proof}
Filter by the images of $Q^i$ for $0\le i\le h$. Every successive layer has the basis just constructed. Arbitrary lifts of those bases form a basis of the filtered module, by finite induction. Their images under substitution have independent initial terms in the corresponding $Z$-degrees.
\end{proof}

\subsection{A calculation at the boundary}
Take $n=1$, $h=1$, $\alpha=4$ and $D=3$. There are four monomials of the specified degree and weight, corresponding to the partitions
\[
 (4,0,0),\ (3,1,0),\ (2,2,0),\ (2,1,1).
\]
The kernel of merging has rank three and $Q^2$ has no terms of degree three. The target has rank three with indices $2,3,4$. Thus the map is an isomorphism in this particular weight, even with only one residual factor.

The situation changes already at $\alpha=6$. The seven partitions into at most three parts are
\begin{gather*}
 (6),\ (5,1),\ (4,2),\ (4,1,1),\\
 (3,3),\ (3,2,1),\ (2,2,2).
\end{gather*}
The layer has rank six and the target has rank five. The missing relation is visible in the determinant
\[
 \det(t_{i+j})_{0\le i,j\le2}.
\]
Its constant and linear terms under substitution vanish, since the matrix of constant terms has rank at most one. Its coefficient of $t_2^3$ is $-1$, and $Q^2$ is still zero in degree three. Hence the kernel is nontrivial in every characteristic. This is the local counterpart of the cubic in the introduction.

\section{Functions vanishing in each direction}\label{normal}
The substitution in Section \ref{rows} discards variables indexed by $0$ and the unit vectors. We explain geometrically what remains. This explanation will also justify the use of coinvariants for a submodule, a step where exactness cannot be assumed.

\subsection{One direction over a moving point}
Let $y=(y_1,\ldots,y_n)$ and $x=(x_1,\ldots,x_n)$ be independent tuples. Give the two variables in coordinate $i$ the same weight $e_i$. In $R[y,x]$ the ideal of the diagonal is
\[
 D=(x_1-y_1,\ldots,x_n-y_n).
\]
For $|u|\ge2$ define
\begin{align*}
 b_u(x,y)&=x^u-y^u\\
 &\quad-\sum_{i:u_i>0} u_i y^{u-e_i}(x_i-y_i).
\end{align*}
The polynomial lies in $D^2$ by expansion in $x-y$. It is homogeneous of weight $u$.

\begin{lem}\label{basisb}
The projection which discards all $x$-monomials of total degree less than two induces an isomorphism of graded $R[y]$-modules
\[
 D^2\ \simeq\ \bigoplus_{|u|\ge2} R[y]x^u .
\]
The inverse sends $x^u$ to $b_u$.
\end{lem}
\begin{proof}
Every polynomial of degree at most one in $x$ is determined by its value and its linear coefficient at $x=y$. Thus such a polynomial in $D^2$ is zero. Subtracting the degree-one Taylor polynomial of $x^u$ at $y$ proves surjectivity and the formula for the inverse.
\end{proof}

In particular the formal variables $Z_u$ can be understood as labels for a basis of $D^2$ over the common point. They record monomials in a direction with their value and first derivative removed. A basis by powers of $x-y$ would also be possible, but the basis in the lemma gives a particularly simple relation with ordinary monomials.

\subsection{Several directions}
Take independent direction tuples $x(1),\ldots,x(h)$ and write $D_i$ for the diagonal ideal between $x(i)$ and $y$. Put
\[
 W_h=\prod_{i=1}^h D_i^2 .
\]
By the change of variables $x(i)\mapsto x(i)-y$, multiplication identifies the exterior tensor product over $R[y]$ of the individual squared ideals with $W_h$. Indeed the image has the monomial basis in the differences in which every direction has degree at least two. The tensor product of the bases of Lemma \ref{basisb} is another basis.

Let $\fr S_h$ permute directions. For any module $A$ with an action of a finite group $G$, write
\[
 A_G=A/\langle a-ga:g\in G,\ a\in A\rangle .
\]
When the group acts by permuting a basis, the quotient is free on the orbits of basis elements. One proof chooses a representative of each orbit and maps every basis vector to its representative. The kernel is the span of the differences. In particular the map from any one member of an orbit to the corresponding quotient basis element has coefficient one.

\begin{prop}\label{direction}
The inclusion of $W_h$ in the full polynomial module induces a split injection on coinvariants as $R[y]$-modules. In weight $\alpha$ the coinvariants of $W_h$ identify with $N_{h,\alpha}$ by discarding direction indices of size less than two and using $y$ in place of the common variable in \eqref{basis}.
\end{prop}
\begin{proof}
In each direction use the projection onto terms of degree at least two followed by the inverse in Lemma \ref{basisb}. Taking the tensor product of the projections gives an equivariant retraction to $W_h$ because the same operation is used on every factor. Passing to coinvariants preserves a retraction. The basis description follows from the orbit calculation on the tensor product basis.
\end{proof}

The splitting is only needed in these local coordinates. There is no need for a global splitting of the first principal parts sequence. Nor is it necessary that the projection be linear over the entire ring of invariant functions. An equivariant splitting on the underlying coefficient modules proves the required injectivity of the natural map.

\subsection{Completion}
Over a field one can replace the polynomial rings in this section by their completions at all the displayed variables. The weight spaces are finite dimensional and the completed spaces are products over all weights. To justify this description for the ideals, choose the finitely many homogeneous generators consisting of products of two differences per direction. A collection of weight components in the ideal can be lifted one weight at a time to coefficients of these generators. For each generator these coefficients assemble into a power series. This proves equality of the completed ideal with the corresponding product of weight spaces.

The same observation applies to a sum over finitely many matchings of products of unsquared pair ideals. For permutation differences one uses the finite set of group elements and coefficients in the underlying power series module. In either case kernels and images of the resulting weight-preserving linear maps can be tested component by component. A choice of lifts in each weight produces a formal lift with no convergence condition beyond the formal product topology. This allows us to use the algebra of Section \ref{rows} inside completed local rings.

When an outside point distinct from $y$ occurs among the directions, its diagonal ideal with $y$ is the unit ideal locally. Its coordinates then contribute an unrestricted power series factor. Permutations of indices at this point merely identify monomials in the same orbit. We will use separate weights at different points, so that the calculations for the common point and the outside points can be made independently.

\section{An auxiliary projective space}\label{carrier}
The products of sections of $B$ will be studied by twisting sheaves which are fixed before choosing $m$. We construct an ambient space on which both the matching conditions and the direction conditions are coherent sheaf operations.

\subsection{A finite map on ordered tuples}
Choose $a>0$ with $A=L^a$ very ample, and let $H=H^0(X,A)$. For $d\ge1$ define
\[
 P_d=\PP(\Sym^d H^*).
\]
A point of the embedding of $X$ by $A$ is a line of linear forms on $H$. Multiply $d$ such linear forms and take the line of the resulting form of degree $d$. This defines
\[
 \pi_d:X^d\longrightarrow P_d .
\]
We use ordinary multiplication in a symmetric algebra. Even when $d!$ vanishes in the field, a product of nonzero forms over a field is nonzero. Thus the map is everywhere defined. Its pullback of $\OO_{P_d}(1)$ is $A^{\bo d}$, where $\bo d$ denotes an external power. This follows from the multilinearity of multiplication on the tautological lines.

\begin{lem}\label{finite}
The morphism $\pi_d$ is finite. Over an algebraically closed field each nonempty geometric fiber has as its set of points one orbit of the symmetric group on the factors.
\end{lem}
\begin{proof}
Unique factorization in the polynomial ring on $H$ recovers the unordered multiset of linear factors with multiplicities. Each factor determines its point of $X$ because $A$ gives a closed immersion. This proves the set-theoretic claim and geometric quasi-finiteness. Properness follows from projectivity of the source and separatedness of the target. A proper quasi-finite morphism is finite \cite{Stacks}.
\end{proof}

The fibers need not be reduced. We will always retain their full completed local modules. In particular we need neither a scheme-theoretic identification of the image with a symmetric product nor separability of the morphism on a repeated-point locus.

For $0\le j<d$ write
\[
 \tau_j:X^j\times X\to P_d
\]
for the finite morphism obtained by repeating the last coordinate $d-j$ times before applying $\pi_d$. The last coordinate is called $y$ and the first $j$ are the directions. This map is finite as the composite of a closed immersion and a finite map. We have
\[
 \tau_j^*\OO_{P_d}(1)=A^{\bo j}\bo A^{d-j}.
\]
For $j=0$ the source is just $X$.

\subsection{Sheaves of products of pairs}
Fix $d$ and a line bundle $M$ on $X$. Write $\Delta_{uv}$ for the ideal on $X^d$ of equality of entries $u$ and $v$. A matching of size $j$ is a set of $j$ disjoint unordered pairs of indices. Set
\[
 K_j=\sum_{\#\mathcal M=j}
       \prod_{\{u,v\}\in\mathcal M}\Delta_{uv}.
\]
We take $K_0=\OO_{X^d}$, and $K_j=0$ if $2j>d$. These ideals form a decreasing filtration. Each is invariant under the permutations of the entries.

Define on $P_d$ the coherent sheaf
\[
 \cA=(\pi_{d*} M^{\bo d})_{\fr S_d}
\]
and the subsheaf
\[
 \cK_j=\im\big(\pi_{d*}(M^{\bo d}K_j)\to\cA\big).
\]
A group acting over the base gives a finite presentation of the coinvariant operation by the maps $1-g$. In particular these definitions make sense for coherent sheaves, and they commute with flat base change and with twisting from $P_d$. It is essential to use the image in the definition of $\cK_j$. Taking coinvariants of the subsheaf and assuming that it sits injectively in $\cA$ would need a separate argument.

\subsection{Sheaves for normal coefficients}
On $X^j\times X$ write $D_i$ for the ideal of equality of direction $i$ with $y$, and set
\begin{align*}
 W_j&=\prod_{i=1}^j D_i^2,\\
 T_j(M)&=M^{\bo j}\bo M^{d-j}.
\end{align*}
The first of these ideals reuses the notation of the local model. Take $W_0=\OO_X$. Define two coherent sheaves on $P_d$ by
\begin{align*}
 \cT_j&=(\tau_{j*}T_j(M))_{\fr S_j},\\
 \cD_j&=(\tau_{j*}(T_j(M)W_j))_{\fr S_j}.
\end{align*}
The natural map $\cD_j\to\cT_j$ is injective. Here and below we may work over an algebraic closure by faithful flatness.

We give details of this last assertion, since it differs from how we defined the matching filtration. At a closed point of the target of a finite morphism the completion of the direct image is the sum of the completions at the points upstairs. Indeed the fiber algebra modulo the maximal ideal is Artinian with finitely many local factors. The corresponding decomposition lifts to the complete finite algebra, and the adic topology on each factor agrees with its maximal ideal topology since the fiber is Artinian. This argument applies to any finite module as well \cite{Stacks}.

The group of direction permutations acts on the summands. On each orbit the coinvariants identify with the coinvariants at one summand by its stabilizer. To see this, transport every summand to a chosen one and add there modulo stabilizer differences. Transport is independent of choices in that quotient, and inclusion of the chosen summand provides the inverse. This gives the identification without a multiplicity factor.

At the chosen tuple use one set of smooth formal coordinates and a line bundle frame at each distinct point. Use these same choices on all occurrences of that point. The stabilizer permutes equal directions. For those at $y$ the completed inclusion splits equivariantly by Proposition \ref{direction} and the completion argument. For all other groups it is the identity on unrestricted power series factors. This proves completed injectivity. Faithful flatness of local completion and coherence give injectivity of sheaves.

\subsection{Summing restrictions}
For a subset $E\subseteq\{1,\ldots,d\}$ of size $j$, put the direction variables into its positions in increasing order and $y$ into every remaining position. Restriction of a section along this map gives a section on the source of $\tau_j$. Sum over subsets and pass to direction coinvariants. The resulting map on the ordered direct image is unchanged by permuting the $d$ entries, because this permutes subsets and only reorders the chosen directions. Hence it defines
\[
 \rho_j:\cA\longrightarrow\cT_j.
\]
It kills $\cK_{j+1}$ since among $j+1$ disjoint pairs there is a pair receiving no direction. That pair is evaluated entirely at $y$ and its equation vanishes.

For a product of $j$ pair equations a nonzero term must assign one direction to each pair. Summing over the two choices in a pair makes the result vanish to second order at the common point. Here is a local verification which does not require expressing an entire local section as a finite sum of decomposable functions on an analytic neighborhood. For a power series $p(u,v)$ with $p(y,y)=0$, the sum
\[
 p(x,y)+p(y,x)
\]
has zero constant term in $x-y$ and linear term the derivative of $p(y,y)$, also zero. Disjoint pairs can be treated one at a time after expanding coefficients in monomials on each factor. Monomials times the pair differences again vanish on their respective diagonals. Under direction coinvariants the order of directions can be chosen by pair, so the $2^j$ choices become a product of these sums.

When points are distinct on a pair, the assertion about the squared diagonal in that direction imposes no condition. More explicitly, in a contributing term every outside point must have been assigned a direction if the common point is forced. The pairs at the common point still admit the preceding independent calculation. We will spell out the resulting map on completions below. Thus for $d\ge2j+1$ we obtain
\begin{equation}\label{rho}
 \bar\rho_j:\cK_j/\cK_{j+1}\longrightarrow\cD_j .
\end{equation}
The factorization can be checked after completion since $\cD_j$ is a coherent subsheaf of $\cT_j$.

\section{Comparison at collisions}\label{comparison}
\begin{theorem}\label{sheaf}
For $d\ge2j+1$ the map \eqref{rho} is surjective. For $d\ge2j+2$ it is an isomorphism.
\end{theorem}
\begin{proof}
We work over an algebraically closed field and check at completed closed points of $P_d$. Points outside the image of $\pi_d$ contribute zero. Elsewhere fix a multiset of size $d$ representing the point. We distinguish the possible multiplicities in this multiset.

\smallskip
\noindent\emph{Step 1. The repeated point.}
Any tuple giving a target summand for $\tau_j$ must have a point of multiplicity at least $d-j$. Since $d-j>d/2$, there is at most one such point. In its absence the target is zero, so surjectivity holds. For injectivity in the range $d\ge2j+2$ we show that in this case $K_{j+1}$ is the whole ring locally.

Indeed let $b$ be the largest multiplicity. If $b>d/2$, there are $d-b\ge j+1$ entries outside that group. Match each of $j+1$ of them with distinct entries of the largest group. Otherwise order the entries in consecutive blocks of equal values, and put $f=\lfloor d/2\rfloor$. Pair entries $i$ and $i+f$ for $1\le i\le f$. Each block has length at most $f$, so all paired values are distinct. We can choose $j+1$ of these pairs. In either construction all selected diagonal ideals are units in the local ring and the product is a unit.

\smallskip
\noindent\emph{Step 2. Splitting off the other points.}
Suppose the point of multiplicity at least $d-j$ exists and call it $y_0$. Let $\ell$ denote the number of entries outside $y_0$, and put
\[
 D=d-\ell,\qquad h=j-\ell .
\]
Then $0\le\ell\le j$. Call the $D$ entries at $y_0$ the main entries. Fix one ordered tuple upstairs. Its stabilizer is a product of $\fr S_D$ and the permutation groups of the other equal-point blocks.

Every size-$j$ matching uses at least $h$ pairs entirely within the main entries. Conversely, every matching of $h$ main pairs can be extended by matching each outside entry with a distinct unused main entry, since
\[
 D-2h=d-2j+\ell\ge\ell+1.
\]
All the added pair ideals are units. Consequently $K_j$ in this completed summand is exactly the size-$h$ matching ideal in the main entries, extended by the unrestricted outside factors.

In the injectivity range the same proof applies to $K_{j+1}$ with $h+1$, since then
\[
 D-2(h+1)=d-2j-2+\ell\ge\ell .
\]
At the endpoint $d=2j+1$ the ideal $K_{j+1}$ is zero. We will only need an image assertion there.

\smallskip
\noindent\emph{Step 3. The source after coinvariants.}
Use smooth formal parameters at $y_0$, say $n$ in number. The completed module of the main entries before imposing matching conditions is a power series ring in $D$ tuples of $n$ variables. The line bundle frames identify it with the coefficient module of the completed external product. In a fixed total weight $\alpha$, passing to main permutation coinvariants identifies a monomial of row exponents $a_1,\ldots,a_D$ with
\[
 \prod_{i=1}^D t_{a_i}\in T_{D,\alpha}.
\]
There is no scalar attached to this identification. It sends a single ordered monomial to its orbit class.

On a single pair, the kernel of restriction to equality in a given weight is spanned by differences of monomials having the same total exponent. A basis of the codomain in that weight is one monomial. Subtracting the monomial with the entire weight in the first row gives generators mapping to $q(a,b)$ in the symmetric notation, up to sign. For disjoint pairs the product ideal is the tensor product of the individual ideals and the remaining free factors in polynomial coordinates over the field. One may see this by expanding in differences within each pair and one free tuple per pair.

Thus the image of $K_j$ after coinvariants, in the main variables, is precisely $(Q^h)_{D,\alpha}$. In the injectivity range the corresponding image of $K_{j+1}$ is $(Q^{h+1})_{D,\alpha}$. The outside groups merely identify monomials within orbits and contribute the same independent factors to both. These computations apply to the completed modules by the homogeneous lifting argument of Section \ref{normal}.

\smallskip
\noindent\emph{Step 4. The target and the restriction.}
For $\tau_j$ the last point is forced to be $y_0$. There are $\ell$ outside directions with their given multiplicities and $h$ directions at $y_0$. All orderings of the directions constitute a single orbit. The target $\cD_j$ therefore has in its main weight $\alpha$ the space $N_{h,\alpha}$ by Proposition \ref{direction}, with exactly the same outside factors as in the source.

To evaluate $\rho_j$, represent a class by a monomial supported on the one chosen ordered summand. For a given subset of positions in the definition of $\rho_j$, restriction to a target summand is nonzero only if its pattern of points gives that chosen source tuple. In particular all outside positions must be selected. Once the subset is chosen, the ordering of the target tuple is determined. Passing to coinvariants identifies it with the fixed target ordering.

Hence there is one contribution for each choice of $h$ main positions. Even repeated outside entries cause no additional coefficient. A main monomial contributes, before discarding low direction indices,
\[
 \sum_{\substack{E\subseteq\{1,\ldots,D\}\\ |E|=h}}
 y^{\sum_{i\notin E}a_i}\prod_{i\in E} Z_{a_i},
\]
where for the moment variables of every index are allowed. An outside monomial is carried unchanged. This formula counts subsets, so equal monomials may occur with multiplicity. It never inserts an additional ordering of a subset.

On a product of $h$ main pair relations the degree-$h$ expression is the product of the linear expressions for the pairs times the residual monomial at $y$. For a pair $q(a,b)$ that linear expression before projection represents the function
\[
 x^a y^b+x^b y^a-x^{a+b}-y^{a+b}.
\]
It belongs to the square of the diagonal ideal, either by expansion or by the factorization
\[
 -(x^a-y^a)(x^b-y^b).
\]
This proves directly that the image is in $\cD_j$ in the completed description, including all patterns of distinct points. After the projection of Proposition \ref{direction}, the expression is exactly that defining $\lambda_h$. In particular discarding $Z_0$ and the $Z_{e_i}$ loses no information on this target.

\smallskip
\noindent\emph{Step 5. Applying the numerical bounds.}
For surjectivity we have $D\ge2h+1$. The representatives from Theorem \ref{local} lie in $Q^h$ and realize every basis vector of the target. The formula works even at $d=2j+1$ when we made no identification of the next matching ideal with $Q^{h+1}$. In the injectivity range $D\ge2h+2$ and the source layer itself has the quotient description required by that theorem. This proves the two claims on completions, and hence the theorem.
\end{proof}

\begin{rem}
The calculation explains why a failure of injectivity at $d=2j+1$ need not be confined to the full diagonal. Although the main group may have enough rows for the abstract algebra isomorphism, a matching of $h+1$ main pairs need not extend to a matching of $j+1$ pairs upstairs. The proof of surjectivity never requires this extension.
\end{rem}

\section{Global sections in a fixed degree}\label{sections}
Fix the integers $j,d$ in the range $d\ge2j+1$. In this section $d$ is held fixed even as $m$ varies. We establish the cohomological interpretation of both sides of Theorem \ref{sheaf}.

\subsection{Two uses of positivity}
Write
\[
 m=aq+b,\qquad 0\le b<a,\qquad M=L^b.
\]
Then $B=M\otimes A^q$. Fix the residue $b$ for the moment. For sheaves on $P_d$ write $(q)$ for twist by $\OO_{P_d}(q)$. All auxiliary sheaves in the preceding two sections were constructed with $M$ and hence stay fixed. By the projection formula, twisting their definitions by $q$ replaces every $M$ there by $B$. In particular the repeated position contributes $B^{d-j}$.

We recall in detail the exactness principle that will be used. Suppose
\[
 \mathcal U\longrightarrow\mathcal V
 \longrightarrow\mathcal W\longrightarrow0
\]
is a fixed right exact sequence of coherent sheaves on a projective scheme with an ample twisting bundle. Break the sequence into two short exact sequences using the image of the first map and its kernel. Serre vanishing kills positive cohomology of both these sheaves for all sufficiently large twists. Taking global sections then gives the same right exact sequence. The identical argument works for finitely many presentations at once. It also works for direct image under a projective morphism with a relatively ample twist, by relative Serre vanishing \cite{Hart,Stacks}. In this case one gets an exact statement about sheaves on the base.

Taking coinvariants is given by just such a presentation
\[
 \bigoplus_{g\in G} \mathcal V
 \xrightarrow{\ (1-g)_g\ } \mathcal V
 \to \mathcal V_G\to0.
\]
This explains why we may compute coinvariants of sections for large twists. The statement uses positivity of the twist on the space where the presentation is fixed. For global sections of direction sheaves we will also need positivity relative to the last coordinate, which is the reason for a separate argument.

\subsection{The matching side}
For large $q$ the preceding principle applied to $\cA$ gives
\begin{align*}
 H^0(P_d,\cA(q))
 &\cong H^0(X^d,B^{\bo d})_{\fr S_d}\\
 &\cong (V^{\otimes d})_{\fr S_d}
 =S_d.
\end{align*}
The product formula over a field gives the second isomorphism. The resulting map on pure tensors is ordinary polynomial multiplication.

For a fixed matching $\mathcal M$ set
\[
 K_{\mathcal M}=\prod_{\{u,v\}\in\mathcal M}\Delta_{uv}.
\]
The direct sum over matchings of size $j$ of the sheaves $\pi_{d*}(M^{\bo d} K_{\mathcal M})$ surjects onto $\cK_j$ by definition and exactness for a finite morphism. Consequently the same statement holds for sections after sufficiently high twist. The sections of each summand are easy to compute because the pairs have disjoint sets of indices.

More precisely the product of pair ideals on disjoint sets of factors is their external tensor product, including structure sheaves in the unused positions. This can be checked on tensor products of affine coordinate rings over $k$. Tensor products of the inclusions of the individual ideals remain injective over the field and the image is the product ideal. For one pair the relevant space is
\[
 H^0(X^2,D\otimes(B\bo B))
 =\ker\big(V\otimes V\to H^0(X,B^2)\big).
\]
Its image in $\Sym^2V$ is exactly $I_2$ because the multiplication map factors through that symmetric quotient. The product formula now gives
\begin{equation}\label{matchsec}
 H^0(P_d,\cK_j(q))=C_{j,d}\subseteq S_d .
\end{equation}
When $d\ge2j+2$, applying this also at $j+1$ and using vanishing for $\cK_{j+1}(q)$ yields
\[
 H^0(P_d,(\cK_j/\cK_{j+1})(q))
 \cong C_{j,d}/C_{j+1,d}.
\]
For $d=2j+1$ the left side is $C_{j,d}$ because there are no matchings of size $j+1$.

\subsection{The common point as base}
The direction sheaf involves $j$ ideals sharing the same variable. Its global sections cannot in general be calculated by multiplying independent spaces of global sections on copies of $X^2$. Instead, project everything to $y$ first.

For $j\ge1$ let
\[
 Z=P_j\times X,\qquad
 \sigma=\pi_j\times\mathrm{id}_X:X^j\times X\to Z
\]
and let $p:Z\to X$ be the second projection. Multiplication of a degree-$j$ form by the $(d-j)$th power of the linear form corresponding to $y$ defines a map
\[
 \mu:Z\longrightarrow P_d .
\]
This morphism is finite. For any nonzero target form only finitely many linear factors can occur and $y$ must represent one of them. For each choice of $y$ the first factor of the source is uniquely determined as a projective point by division. The same properness argument as for $\pi_d$ applies. We have
\begin{align*}
 \tau_j&=\mu\circ\sigma,\\
 \mu^*\OO_{P_d}(1)&=\OO_{P_j}(1)\bo A^{d-j}=:\mathcal H.
\end{align*}
In particular $\mathcal H$ is ample as well as relatively ample for $p$.

Define the fixed sheaf
\[
 \cE=\sigma_*(T_j(M)W_j)
\]
on $Z$. Direction permutations act over $Z$. Because $\mu$ is finite it commutes with taking cokernels, giving
\[
 \cD_j=\mu_*(\cE_{\fr S_j}).
\]
Relative Serre vanishing for $p$ and the presentation by permutation differences give for all large $q$
\begin{align}
 p_*(\cE_{\fr S_j}\otimes\mathcal H^q)
 &\cong \big(p_*(\cE\otimes\mathcal H^q)\big)_{\fr S_j},
 \label{rel}\\
 R^i p_*(\cE_{\fr S_j}\otimes\mathcal H^q)&=0
 \quad(i>0).\notag
\end{align}
The first isomorphism follows from the natural surjection before taking relative sections. In particular it is compatible with the map from the ordered direction sheaf. We next compute the ordered direct image.

\begin{lem}\label{relative}
Put $p'=p\circ\sigma$. For $m$ sufficiently large the following isomorphism is equivariant for direction permutations:
\[
 p'_*(T_j(B)W_j)\ \cong\ U^{\otimes j}\otimes B^{d-j}.
\]
The inclusion into the direct image without $W_j$ is the tensor product of the inclusions $U\subset V\otimes\OO_X$ with the same final twist.
\end{lem}
\begin{proof}
Over the base $X$ with coordinate $y$, the sheaf $D^2$ on $X^2$ is flat. Indeed $\OO_{X^2}$ is flat and the quotient by $D^2$ is finite locally free over the base by the first principal parts sequence. The kernel remains flat and the inclusion stays injective after any base change. Twisting by a line bundle leaves flatness unchanged.

The product $W_j$ is the tensor product over the base of the corresponding individual ideals on the fiber product. For example on affine opens this follows by tensoring their inclusions one at a time, using flatness of all the other factors over the base. The image of the tensor product is the product ideal. The same argument shows that forming this product commutes with restriction to fibers and that the resulting sheaf is base flat.

For $m$ large the sheaf $p_1^*B\otimes D^2$ has direct image $U$ by Lemma \ref{firstjet}, and higher cohomology vanishes on all fibers. The latter follows also directly from the exact sequence on the fiber: $B$ has zero higher cohomology by Serre vanishing, and its sections surject onto the first jets at every point by very ampleness. Cohomology and base change give the identification of each fiber of $U$ with these sections \cite[III, \S12]{Hart}.

On the fiber product, the product formula for cohomology over a field gives the tensor product of those spaces of sections and zero higher cohomology. Flatness and cohomology and base change again show that the direct image is a vector bundle commuting with restriction to fibers. The natural map from the tensor product of the individual direct images is an isomorphism on every fiber, hence is an isomorphism. The last twist is pulled back from the base. Functoriality proves equivariance and the assertion about inclusions.
\end{proof}

\begin{prop}\label{dirsec}
For fixed $j,d$ with $d\ge2j+1$ and all sufficiently large $m$,
\[
 H^i(P_d,\cD_j(q))
 \cong H^i(X,(\Sym^jF)(d))
\]
in every index, and these groups vanish for $i>0$.
\end{prop}
\begin{proof}
For $j=0$ the assertion is the projection formula for the full diagonal followed by Serre vanishing. For $j>0$, finite direct image under $\mu$, \eqref{rel} and the Leray spectral sequence reduce the calculation on $Z$ to the cohomology on $X$ of
\[
 (U^{\otimes j}\otimes B^{d-j})_{\fr S_j}
  =(\Sym^j U)\otimes B^{d-j}.
\]
By Lemma \ref{firstjet} this is $(\Sym^jF)(d)$. Serre vanishing on $P_d$ for the fixed sheaf $\cD_j$ gives the asserted vanishing. The finitely many residues $b$ may be treated simultaneously by taking the maximum of their thresholds.
\end{proof}

\subsection{Compatibility with the normal coefficient}
We must verify that the map between the two spaces computed above is the intrinsic map from the ideal filtration. An identification of dimensions alone would be insufficient for this purpose.

Take a product of $j$ quadrics and $d-2j$ linear forms. Lift each quadric to an ordered tensor in the kernel of multiplication on a pair, and put the linear forms in the residual positions. In the sum of restrictions defining $\rho_j$, every surviving subset takes one entry from each pair. The residual factors are evaluated at $y$. For a tensor $\sum u_\nu\otimes v_\nu$ on one pair, the two possible choices give
\[
 \sum_\nu\big(u_\nu(x)v_\nu(y)
       +v_\nu(x)u_\nu(y)\big).
\]
Under the identification of Lemma \ref{firstjet}, this is the class of the quadric in $F(2)$. One verification is to differentiate the homogeneous polynomial in the ambient vector space and evaluate at the lift of $y$. The coefficient vector lies in the Euler kernel because the value of the equation is zero. Its image in the differentials on $X$ vanishes for the same reason. The conormal inclusion sends the class of the equation to precisely this differential.

Multiplying these expressions over the pairs computes the class in $\Sym^j F$ by the multiplication isomorphism for a regular immersion. The directions are distinguishable before passing to the quotient, so this product uses each pair once. Reordering the directions after restriction has no effect on their coinvariants. In particular the resulting expression is the ordinary symmetric product, with no coefficient $j!$. The same argument for $j=0$ is evaluation on the full diagonal.

It follows that the map on sections in Theorem \ref{sheaf} is the map of Proposition \ref{reduce} on $C_{j,d}$, factored through $C_{j+1,d}$ when defined. Surjectivity on sections follows for large $q$ by Serre vanishing on the fixed kernel of the sheaf map. In the isomorphism range no kernel remains.

\begin{cor}\label{fixed}
For fixed $s\ge1$ and fixed $d\ge2s-1$, all the assertions of Theorem \ref{main} applicable to this degree hold for every sufficiently large $m$, where the threshold at this stage may depend on $d$.
\end{cor}
\begin{proof}
Use Theorem \ref{sheaf} and Proposition \ref{dirsec} for $0\le j<s$. The inequalities $d\ge2j+1$ hold throughout, and when $d\ge2s$ we have $d\ge2j+2$ throughout. The compatibility just proved gives exactly the hypotheses of Proposition \ref{reduce}.
\end{proof}

\section{Uniformity in the polynomial degree}\label{uniform}
There is a quantifier issue in using the finite morphism $\pi_d$. Both its target and the coherent sheaves being twisted depend on $d$. Nothing in Serre vanishing for a single such sheaf bounds the resulting threshold as $d$ varies. To finish, we use a fixed finite interval of degrees to establish regularity in the varying ambient space.

\subsection{Regularity of the sheaf power}
Recall that a coherent sheaf $\mathcal G$ on projective space is $T$-regular when
\[
 H^i(\mathcal G(T-i))=0\qquad(i>0).
\]
By the Castelnuovo--Mumford lemma it is then $(T+b)$-regular for every $b\ge0$, and the multiplication maps
\[
 H^0(\mathcal G(u))\otimes S_1
 \longrightarrow H^0(\mathcal G(u+1))
\]
are surjective for $u\ge T$ \cite{Mum,Laz}. The lemma can be applied separately to each embedding, provided the integer $T$ is independent of that embedding.

\begin{prop}\label{regbound}
For fixed $s\ge1$ and all sufficiently large $m$,
\[
 \reg(\II^s)\le 2s+r .
\]
\end{prop}
\begin{proof}
Set $T=2s+r$. For $1\le i\le r+1$ the degrees $T-i$ are in the fixed interval
\[
 [2s-1,2s+r-1].
\]
Apply Corollary \ref{fixed} in this finite list to obtain the required vanishings for all sufficiently large $m$ simultaneously.

For $i>r+1$ use
\[
 0\to\II^s(T-i)\to\OO_{\PP}(T-i)
 \to\OO_{sX}(T-i)\to0.
\]
The last sheaf has support of dimension $r$, so its cohomology in degree $i-1$ vanishes. Projective space has $H^i(\OO_{\PP}(T-i))=0$ since $T\ge0$, including when $i=\dim\PP$. Thus $H^i(\II^s(T-i))=0$ as well. These indices need no estimate involving the size of the ambient space.
\end{proof}

\subsection{Propagation of the products}
\begin{proof}[Proof of the positive assertions of Theorem \ref{main}]
Apply the preceding proposition and Corollary \ref{fixed} for all exponents $1\le u\le s$ and all degrees from $2u-1$ through $2u+r$. These are finitely many requirements. Fix $m$ at or above the resulting common threshold.

For each $u$, put $T_u=2u+r$. For $d\ge T_u$ regularity gives
\[
 (J_u)_{d+1}=S_1(J_u)_d.
\]
The fixed-degree theorem gives $(J_u)_{T_u}=C_{u,T_u}$. Since $S_1 C_{u,d}=C_{u,d+1}$, induction proves the product equality in every subsequent degree. The intervening ordinary power agrees by the two inclusions. In particular for $u=1$ we have proved that $I$ is generated by quadrics.

For $d\ge T_u$ and $i>0$ the same regularity gives $H^i(\II^u(d))=0$. The fixed interval supplies all earlier degrees down to $2u-1$. This proves parts one and two for every $u\le s$.

For the normal coefficient assertion take $j=s-1$. In \eqref{seq} the vanishing of $H^1(\II^{j+1}(d))$ gives surjectivity from $H^0(\II^j(d))$ for $d\ge2j+1$. This is $C_{j,d}$ by part one if $j>0$ and $S_d$ if $j=0$. The two neighboring higher cohomology groups in the same sequence give the required higher vanishing for $(\Sym^jF)(d)$. Finally for $d\ge2j+2$ part one identifies the kernel with $C_{j+1,d}$. This proves all assertions except the nonvanishing, which we prove in Section \ref{obstruction}.
\end{proof}

\subsection{Regularity of the homogeneous ideal}
The distinction between sheaf regularity and module regularity can now be quantified. We use the standard graded convention for the regularity of a module over $S$ \cite{Eis}.
\begin{cor}\label{module}
For fixed $s$ and all sufficiently large $m$,
\[
 \reg_S I^s\le 2s+r .
\]
If $I\ne0$ then $\reg_S I^s\ge2s$.
\end{cor}
\begin{proof}
The zeroth local cohomology of $I^s$ with support in $\fr m$ is zero since the module is an ideal in a polynomial ring. Its first local cohomology is the discrepancy between $I^s$ and the graded module of sections of $\II^s$. In nonnegative degrees this is $J_s/I^s$ and vanishes from $2s$ onward. If $\dim\PP\ge1$ the negative-degree sections vanish as well. In projective dimension zero the embedding has zero ideal and the bound is immediate.

In indices $i\ge2$ the local cohomology in degree $d$ is $H^{i-1}(\PP,\II^s(d))$. Proposition \ref{regbound} and propagation of regularity kill it for $d\ge 2s+r-(i-1)$. The local cohomology criterion for regularity gives the upper bound. If $I\ne0$ the ideal is generated by quadrics and $I^s$ has nonzero generators in degree $2s$, giving the lower bound.
\end{proof}

This proof of uniformity uses no resolution of a symmetric power of the conormal bundle. The change in order of operations is useful in small characteristic. We first compute the normal coefficient on a product of copies of $X$, then use ordinary regularity of the ideal sheaf power in the ambient space. In particular exactness of the symmetric power of a sequence of bundles is never required.

\section{Low degrees and the exact defect}\label{low}
Suppose now $X$ is geometrically integral and of positive dimension. We establish the two ends of the degree interval by rather different arguments. The lower bound uses only nondegeneracy, whereas sharpness uses positivity to construct many independent sections with prescribed multiplicative relations.

\subsection{Vanishing below the first possible degree}
\begin{lem}\label{translation}
For every complete very ample embedding in this setting,
\[
 (I^{(s)})_d=0\qquad (0\le d\le s).
\]
\end{lem}
\begin{proof}
Work over an algebraic closure using Lemma \ref{symbolic} and base change. Let $P$ be a homogeneous form of degree $d$ in the symbolic power. For a nonzero vector $y$ on the cone and an arbitrary ambient vector $w$, the polynomial
\[
 P(y+zw)
\]
in the parameter $z$ is divisible by $z^s$. Indeed the equation lies in the $s$th power of the local ideal at $y$, which is contained in the $s$th power of the maximal ideal there. Pulling back to the local ring of the line at zero proves the divisibility. Its coefficient in degree $d$ is $P(w)$ by homogeneity.

If $d<s$ we already obtain $P(w)=0$. If $d=s$, putting $z=1$ gives
\[
 P(y+w)=P(w).
\]
Thus the polynomial is invariant under translations by every nonzero cone vector. Such vectors span the ambient vector space because the variety is nondegenerate, and their nonzero scalar multiples are still cone vectors. Composing translations shows that the function is constant on the entire space. It is zero at the origin since $d=s\ge1$. The field is infinite, so zero as a function implies zero as a polynomial.
\end{proof}

Using the full polynomial in $z$ is important in this proof. For example in characteristic $p$ the vanishing of the first derivative of a $p$th power supplies no translation invariance under a finite displacement. The local ideal condition supplies every coefficient below degree $s$ at once.

\subsection{An equation with exact order}
Choose a very ample power $L^c$ and work again over the algebraic closure. There exist two sections $a,b$ of $L^c$ with nonconstant ratio. Indeed the ratios of sections in a complete very ample system generate the function field on a coordinate chart, and that field has positive transcendence degree. A nonconstant ratio over an algebraically closed field is transcendental over the base field.

For fixed $s$ and $m$ sufficiently large, choose a nonzero section $z$ of $L^{m-2sc}$. The $2s+1$ sections
\[
 w_i=z a^{2s-i}b^i\in V,\qquad 0\le i\le2s,
\]
are linearly independent. Dividing a scalar relation by $za^{2s}$ at the generic point would give a polynomial relation on $b/a$.

\begin{prop}\label{minor}
The form
\[
 P_s=\det(w_{i+j})_{0\le i,j\le s}
\]
is nonzero, belongs to $I^{(s)}$, and does not belong to $I^{(s+1)}$.
\end{prop}
\begin{proof}
The $w_i$ extend to a basis of $V$. Set $w_s=1$ and the remaining $w_i$ to zero in the polynomial ring. The resulting matrix is the permutation matrix reversing the columns, so the specialization of the determinant is $1$ or $-1$. This works also in characteristic two.

On the cone the matrix has rank at most one. For instance at the generic point its entries are the product of a common scalar and the corresponding powers of $b/a$. In $S_I$ the entry $w_0$ is a unit because it is a nonzero linear form and $I_1=0$. Subtract the appropriate multiples of the first row from each other row. Apart from the pivot the remaining square block has entries
\[
 w_{i+j}-w_iw_j/w_0,\qquad 1\le i,j\le s .
\]
Each belongs to $IS_I$. Expansion along the first column gives membership of $P_s$ in $I^s S_I$. Nonmembership in the next symbolic power follows from Lemma \ref{translation} with exponent $s+1$ and the nonvanishing just proved.
\end{proof}

The initial degree $\alpha(I^{(s)})$ is therefore $s+1$ for all large $m$. For $s=1$ the construction gives a nonzero quadric. For a fixed finite set of exponents the same argument applies to all of them by increasing $m$ once. It is also possible to choose the sections $a,b$ once and to change only $z$ with $s$ and $m$.

\subsection{Consequences for colons}
For a graded ideal $H$ write $H_{\ge b}$ for its truncation, the sum of its homogeneous pieces of degrees at least $b$. The conclusion of Theorem \ref{main}, together with $I_1=0$, is the ideal identity
\begin{equation}\label{truncation}
 I^s=(I^{(s)})_{\ge 2s}.
\end{equation}
Here and below $m$ is large enough for the indicated finitely many exponents.

\begin{prop}\label{colons}
For every $a\ge0$,
\[
 (I^s:\fr m^a)=(I^{(s)})_{\ge2s-a}.
\]
For every nonzero linear form $u$ the same equality holds with $\fr m^a$ replaced by $u^a$.
\end{prop}
\begin{proof}
The right side lies in the first colon by \eqref{truncation} and homogeneity. The first colon lies in the second. Conversely if $u^a f\in I^s$ with $f$ homogeneous and nonzero then $f\in I^{(s)}$ since $u$ is a unit in $S_I$. Also $u^af$ is nonzero in the polynomial ring, so $\deg f+a\ge2s$. This gives both equalities component by component.
\end{proof}

\begin{proof}[Proof of Theorem \ref{exact}]
Use \eqref{truncation} and Lemma \ref{translation}. Between degrees $s+1$ and $2s-1$, multiply the determinant in Proposition \ref{minor} by the required power of any nonzero linear form. This gives nonzero symbolic elements where the ordinary power is zero. Nonvanishing of the vector spaces descends from the algebraic closure.

By Proposition \ref{colons} the first colon equal to the full symbolic power occurs when $2s-a\le s+1$, or $a\ge s-1$. For the last claim apply \eqref{truncation} to the target power $t$. If $s\ge2t-1$ then $s\ge t$ and $s+1\ge2t$. The nested symbolic powers and the lower degree bound give containment in $I^t$. If $s<2t-1$ the initial degree $s+1$ is below $2t$, giving failure of containment. This includes the case $s=1$.
\end{proof}

The first equality of consecutive colons is another convention for the saturation number \cite{HKM}. The two conventions agree because if $(H:\fr m^a)=(H:\fr m^{a+1})$, taking a further colon by $\fr m$ preserves equality and induction gives stability at every later step.

\subsection{A strengthened containment with an irrelevant factor}
\begin{cor}\label{enhance}
Fix $s\ge t\ge1$. For all sufficiently large $m$ and every $a\ge0$,
\[
 \fr m^a I^{(s)}\subseteq I^t
 \quad\Longleftrightarrow\quad a+s+1\ge2t .
\]
If $s<t$, the containment fails for every $a$ for all sufficiently large $m$.
\end{cor}
\begin{proof}
The first claim follows from Proposition \ref{colons} at exponent $t$, the inclusion of symbolic powers and the initial degree. For $s<t$, a form of exact order $s$ exists over the algebraic closure by Proposition \ref{minor}. Multiplication by powers of a linear form preserves its exact order at the generic point. Any asserted containment would survive extension of the field, a contradiction.
\end{proof}

The result gives an entire finite diagram of containments on a single embedding. Given $N$, take the maximum of the thresholds for $s,t\le N$. In the resulting family the least exponent $s$ giving containment in $I^t$ is $2t-1$ whenever $2t-1\le N$. This formulation keeps track of where the diagram ends. Letting $N$ tend to infinity changes the embedding.

\section{An obstruction at the preceding twist}\label{obstruction}
We now settle sharpness of interpolation. It is enough to compare data at two distinct points. For a normal coefficient of order $j$ at the point $y$, evaluate all its linear slots at a second point $x$. At the twist $2j$, exchanging $x$ and $y$ gives a compatibility condition on polynomial data. Global sections of the twisted symmetric conormal bundle need not satisfy it.

\subsection{Evaluation at a pair of points}
Assume $X$ is geometrically integral of positive dimension and extend to an algebraic closure. Let $j\ge1$. By Lemma \ref{firstjet} there is a natural inclusion
\[
 (\Sym^j F)(2j)=(\Sym^j U)\otimes B^j
 \hookrightarrow \Sym^j V\otimes B^j .
\]
Here the symmetric power of the inclusion is injective because its cokernel before applying the symmetric power is locally free, so the original sequence splits locally. Evaluating the bundle at $y$ and all $V$ factors at $x$ gives a linear map
\[
 E_{x,y}:H^0(X,(\Sym^j F)(2j))
 \longrightarrow B_x^j\otimes B_y^j.
\]
We identify the target of $E_{y,x}$ with this line by switching the factors.

\begin{lem}\label{exchange}
For a section $\eta$ induced by an element of $I_2^j$,
\[
 E_{x,y}(\eta)=E_{y,x}(\eta)
\]
for all points $x,y$.
\end{lem}
\begin{proof}
For one quadratic tensor $\sum u_\nu\otimes v_\nu$, the normal coefficient evaluated in the other slot is
\[
 \sum_\nu
 \big(u_\nu(x)v_\nu(y)+v_\nu(x)u_\nu(y)\big).
\]
This expression is symmetric. The evaluation of an ordinary symmetric product of $j$ such coefficients is their product. Finite linear combinations preserve the identity.
\end{proof}

There is a useful contrast between two consecutive twists. At twist $2j+1$, an additional factor evaluated only at $y$ can distinguish the two orders of the points. At twist $2j$, every factor is already involved in an equation. The next lemma shows that symmetry is a genuine restriction even if only a single ordered pair is tested.

\begin{lem}\label{asym}
For fixed distinct geometric points $x,y$ and all sufficiently large $m$, there is a section $\eta$ of $(\Sym^j F)(2j)$ with
\[
 E_{x,y}(\eta)\ne0,\qquad E_{y,x}(\eta)=0.
\]
\end{lem}
\begin{proof}
On $X\times X$ take the fixed ideal $D^2$ of the squared diagonal. The two reduced points $(x,y)$ and $(y,x)$ are disjoint from that diagonal. Consequently restriction of $D^2$ to their union is the structure sheaf of the union. Twist by $(L\bo L)^m$. Serre vanishing on the kernel of restriction gives a section
\[
 f\in H^0(X^2,D^2\otimes(B\bo B))
\]
whose value at $(x,y)$ is nonzero and whose value at $(y,x)$ is zero.

Pushing to the second factor and using Lemma \ref{firstjet} identifies $f$ with a section of $U\otimes B=F(2)$. Its evaluation in the other slot is exactly the original function with values in $B\bo B$. Take its $j$th symmetric power. Since the nonzero value is in a line over a field, its $j$th power is nonzero in every characteristic. This gives the asserted section.
\end{proof}

\begin{proof}[Proof of the nonvanishing in Theorem \ref{main}]
Take $j=s-1$. By the product assertion already proved at exponent $j$ we have
\[
 H^0(\PP,\II^j(2j))=I_2^j.
\]
Every element in the image of this space in the normal coefficient bundle satisfies Lemma \ref{exchange}. Lemma \ref{asym} supplies a section outside that image. The cokernel injects into $H^1(\PP,\II^{j+1}(2j))$ by \eqref{seq}. The nonvanishing over the algebraic closure descends by field extension.
\end{proof}

\subsection{Growth of the obstruction}
The same proof gives more than a single nonzero class. Fix any $N$ distinct unordered pairs of distinct geometric points. Such a choice exists since a positive-dimensional variety over an algebraically closed field has infinitely many closed points. Choose an ordering for each pair. The differences
\[
 E_{x_i,y_i}-E_{y_i,x_i},\qquad 1\le i\le N,
\]
take values in $N$ separate lines. They vanish on every polynomial representative in the preceding proof. Prescribe the values of $f$ in Lemma \ref{asym} at all $2N$ ordered points at once, choosing one nonzero value and all others zero. Serre vanishing still applies because the set is fixed before $m$ is increased. Taking symmetric powers gives surjectivity of the collection of differences onto the sum of the $N$ lines. In particular
\[
 \lim_{m\to\infty}
 \dim_k H^1(\PP,\II^s(2s-2))=+\infty
 \qquad(s\ge2\text{ fixed}).
\]
There is no dependence on an ordering convention in this dimension bound. Reversing an order changes a difference by a sign and leaves its kernel unchanged, also in characteristic two.

\section{Hilbert functions of infinitesimal neighborhoods}
The cohomology assertion allows a numerical calculation at the last degree of disagreement. We record it also in higher degrees, where it determines the Hilbert function of the ordinary power quotient.

\subsection{Euler characteristics}
Write $v=\dim V$. For a coherent sheaf $E$ on $X$, let $\chi(E)$ denote the alternating sum of its cohomology dimensions over $k$. Define the polynomial in $d$
\[
 P_{s,m}(d)=\sum_{j=0}^{s-1}
               \chi((\Sym^j F)(d)).
\]
Polynomiality follows from the Hilbert polynomial theorem for Euler characteristics. The filtration of $\OO_{sX}$ by the ideal powers has exactly these associated graded sheaves before twisting, so this is the Hilbert polynomial of the infinitesimal neighborhood.

\begin{prop}\label{hilbert}
Fix $s$. For all sufficiently large $m$ and every $d\ge2s-1$,
\begin{align*}
 \dim (S/J_s)_d &= P_{s,m}(d),\\
 \dim (J_s)_d &= \binom{v+d-1}{d}-P_{s,m}(d).
\end{align*}
For $d\ge2s$ the same formulas hold with $I^s$ replacing $J_s$. At $d=2s-1$ the dimension of the defect is
\[
 \binom{v+2s-2}{2s-1}-P_{s,m}(2s-1).
\]
\end{prop}
\begin{proof}
Theorem \ref{main} gives surjectivity of restriction to $sX$ and vanishing of all higher cohomology of $\OO_{sX}(d)$ by its ideal sequence. Thus the quotient by $J_s$ has dimension the Euler characteristic, and subtraction gives the second formula. The remaining statements follow from equality above the threshold and vanishing of the ordinary power below it.
\end{proof}

The formula can be evaluated without computing the ideal in projective space. In the Grothendieck ring of vector bundles on $X$, let $[E]$ denote the class of a bundle and use the series
\[
 \sigma_z(E)=\sum_{j\ge0}[\Sym^j E]z^j.
\]
For a short exact sequence of vector bundles the series of the middle term is the product of the series of the outer terms. Indeed filter each symmetric power by the number of factors in the subbundle. A local splitting identifies the graded pieces with tensor products of symmetric powers, and changes of splitting preserve the filtration and its graded identifications. The argument is valid in positive characteristic.

By the conormal and restricted Euler sequences,
\[
 \sigma_z(F)\,\sigma_z(\Omega_X^1)
 \,\sigma_z(\OO_X)=\sigma_z((B^{-1})^{\oplus v}).
\]
The last two elementary series can be evaluated explicitly, giving
\begin{equation}\label{kformula}
 \sigma_z(F)=
 \frac{1-z}{(1-[B^{-1}]z)^v\,\sigma_z(\Omega_X^1)}.
\end{equation}
Every denominator has constant coefficient one. Thus inversion is a formal recursion over the integers. To obtain $P_{s,m}(d)$ one keeps the first $s$ coefficients, tensors each with $B^d$ and takes the sum of their Euler characteristics. Applying the Euler characteristic only after the products is important since it is additive and generally not multiplicative.

\subsection{The square and the cube}
For $s=2$ formula \eqref{kformula} gives
\[
 P_{2,m}(d)
 =v\chi(B^{d-1})-\chi(\Omega_X^1(d)).
\]
Indeed $[F]=v[B^{-1}]-1-[\Omega_X^1]$ and the contribution of $\OO_X$ cancels the term $-1$. At $d=3$ one therefore obtains
\begin{align*}
 \dim (J_2/I^2)_3
 &=\binom{v+2}{3}-v\chi(B^2)\\
 &\qquad+\chi(\Omega_X^1(3)).
\end{align*}
This is the total length of the defect for a geometrically integral variety in the high embedding range, since the defect is concentrated in degree three.

For $s=3$ one can remove the factor $1-z$ by taking partial sums. If $E=\Omega_X^1$, the degree-two coefficient of $\sigma_z(E)^{-1}$ is
\[
 [E\otimes E]-[\Sym^2 E]=[\textstyle\bigwedge^2 E].
\]
The equality follows from the defining exact sequence of the symmetric square of a vector bundle, including in characteristic two. Consequently
\begin{align*}
 P_{3,m}(d)&=\binom{v+1}{2}\chi(B^{d-2})\\
 &\quad-v\chi(\Omega_X^1(d-1))\\
 &\quad+\chi(\Omega_X^2(d)).
\end{align*}
This computes the top defect at degree five. It does not by itself compute the degree-four part, where the restriction map need not be covered by the interpolation theorem.

More generally the identity between exterior and symmetric power series gives
\begin{align*}
 P_{s,m}(d)
 &=\sum_{i=0}^{\min(r,s-1)}(-1)^i
 \binom{v+s-2-i}{s-1-i}\\
 &\qquad\qquad\cdot\chi(\Omega_X^i(d-s+1+i)).
\end{align*}
For completeness, the identity used here follows by fixing positive total degree in the Koszul complex of the symmetric algebra of a locally free module on its degree-one variables. Locally the variables are a regular sequence and every positive-degree strand is exact. Taking alternating sums gives the reciprocal of $\sigma_z(E)$ as $\sum_i(-1)^i[\bigwedge^i E]z^i$. Multiplying \eqref{kformula} by $(1-z)^{-1}$ takes partial sums, and extracting degree $s-1$ gives the displayed expression.

\subsection{Size of the last defect}
Let $X$ be geometrically integral of dimension $r>0$ and fix $s\ge2$. As $m$ grows, $v$ is a polynomial in $m$ of degree $r$ with positive leading coefficient, by Serre vanishing and the Hilbert polynomial of $L$. Each Euler characteristic in the last formula at $d=2s-1$ is $O(m^r)=O(v)$. The largest power of $v$ in the binomial factors is $s-1$, so
\[
 P_{s,m}(2s-1)=O(v^s).
\]
In particular the last symbolic piece occupies an increasing fraction of the ambient polynomial space:
\[
 \frac{\dim (J_s/I^s)_{2s-1}}
      {\dim S_{2s-1}}
 =1-O(v^{1-s}).
\]
The leading correction is also explicit. Write
\[
 v=\gamma m^r+O(m^{r-1}),\qquad \gamma>0 .
\]
In the sum the term $i=0$ has leading factor $\chi(B^s)=s^r v+o(v)$. The terms with $i>0$ have order at most $v^{s-1}$. Hence
\[
 P_{s,m}(2s-1)=
 \frac{s^r}{(s-1)!}v^s+o(v^s).
\]
This gives an asymptotic count of the independent conditions for symbolic multiplicity at the last exceptional degree. The single explicit determinant proves existence and exact order, while this calculation quantifies how many linearly independent forms occur.

\section{Examples and limits of the conclusions}
\subsection{Curves}
Let $X$ be a smooth geometrically integral curve of genus $g$ and put $e=\deg B$. Then $v=e+1-g$ for $e$ large by Riemann--Roch. In the formula for $P_{s,m}$ only $i=0,1$ can occur. For $s\ge2$ one gets
\begin{align*}
 P_{s,m}(d)
 &= \binom{v+s-2}{s-1}
       \big((d-s+1)e+1-g\big)\\
 &\quad-\binom{v+s-3}{s-2}
       \big((d-s+2)e+g-1\big).
\end{align*}
Here the second line uses $\deg\Omega_X^1=2g-2$. At exponent two this gives
\begin{align*}
 \dim (J_2/I^2)_3
 &=\binom{v+2}{3}-v(2e+1-g)\\
 &\quad+3e+g-1.
\end{align*}

For $X=\PP^1$ the expression reduces to $\binom{e-1}{3}$. Indeed substituting $v=e+1$ gives
\[
 \binom{e+3}{3}-(e+1)(2e+1)+3e-1,
\]
which expands to $(e-1)(e-2)(e-3)/6$. This agrees with the dimension predicted by the familiar cubic minors of the rational normal curve. One can see independence of that many minors directly. Take the matrix with rows indexed by $0,1,2$ and columns by $0,\ldots,e-2$, having entry $x_{i+j}$. For columns $a<b<c$ the diagonal monomial
\[
 x_a x_{b+1}x_{c+2}
\]
is the lexicographically leading monomial for $x_0>x_1>\cdots>x_e$. To obtain the smallest index $a$ one must pair the first row with the first column, and the same argument applies to the remaining two rows. The leading monomials recover the ordered triples, proving independence. Each determinant vanishes twice by the rank-one calculation. In the high embedding range the dimension formula therefore proves that these minors form a basis, in any characteristic.

\subsection{A Veronese example}
For $X=\PP^r$, $r\ge1$, take $B=\OO_{\PP^r}(m)$. Then $v=\binom{m+r}{r}$. The Euler sequence on the original projective space gives
\begin{align*}
 \chi(\Omega_X^1\otimes B^3)
 &=(r+1)\binom{3m-1+r}{r}\\
 &\quad-\binom{3m+r}{r}.
\end{align*}
Consequently for high Veronese embeddings the defect at exponent two has dimension
\begin{align*}
 &\binom{v+2}{3}-v\binom{2m+r}{r}\\
 &\qquad +(r+1)\binom{3m-1+r}{r}
        -\binom{3m+r}{r}.
\end{align*}
Every variable of the ambient polynomial ring annihilates this vector space by Proposition \ref{colons}. Thus the entire defect module is a sum of copies of the residue field shifted to degree three. This last assertion uses the saturation threshold as well as the numerical formula.

For a fixed exponent $s$ the same embedding contains the explicit minor obtained from
\[
 w_i=X_0^{m-i}X_1^i,\qquad 0\le i\le2s,
\]
when $m\ge2s$. Here $X_0,X_1$ are homogeneous coordinates on the original space and the $w_i$ are separate linear coordinates on the target. The elementary lower bound is therefore effective even though the global comparison proof has not supplied an effective value of $m_0$.

\subsection{A sharpness check for interpolation}
The positive cohomology bound for squares cannot be lowered uniformly to degree two. For a rational normal curve of degree $e$, the Euler characteristic of $\OO_{2X}(2)$ is
\[
 (e+1)^2-(2e-1)=e^2+2.
\]
This follows from the square formula for Euler characteristics, which holds in every degree regardless of positivity. Since $2X$ has dimension one its space of sections has dimension at least its Euler characteristic. The ambient quadrics have dimension $\binom{e+2}{2}$. The difference
\[
 e^2+2-\binom{e+2}{2}=\frac{(e-1)(e-2)}2
\]
is positive for $e\ge3$. Therefore $H^1(\II^2(2))$ is nonzero for arbitrarily positive embeddings. This obstruction concerns the cokernel of restriction. It occurs in a degree where the saturation defect itself is zero.

\subsection{Questions left by the two bounds}
The saturation threshold $2s$ is sharp for each fixed $s\ge2$ on a geometrically integral variety of positive dimension. For interpolation, Section \ref{obstruction} proves sharpness in the same range. Determining the full obstruction space calls for an image calculation when there is no residual factor. At $d=2j$ a pattern with two equal blocks of size $j$ no longer singles out a common point. The two possible choices of common point impose compatibility conditions on the direction data. Our proof avoids this ambiguity by the strict inequality $d-j>d/2$.

A second question concerns effectiveness in the embedding. The proof reduces the required threshold to finitely many Serre vanishing bounds on products and their finite images. Estimating these bounds in terms of the original embedding would permit comparisons with explicit curve bounds. In particular it would be useful to know which families allow a threshold on the embedding independent of the exponent. The finite-interval argument alone gives no such conclusion.

Finally smoothness enters both the conormal filtration and the formal coordinates used at collisions. For a singular variety the associated graded algebra of the immersion may have additional relations, and the completed local ring at a point need not have an independent row monomial basis. Extending the comparison would require accounting for those two changes together.

\end{document}